\documentclass[11pt,a4paper]{article}

  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  
  \newcommand{\LatinReferences}{}

\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{booktabs,array,longtable,enumitem,fancyhdr}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integral Classes of Quadratic Catalysts Attaining All Determinantal Bounds},
 pdfauthor={Chunqing Liu and Chuyu Liu},
 pdfkeywords={arithmetic tensor geometry, exact catalysis, quadratic order, Picard group, Smith normal form}}
\allowdisplaybreaks[2]
\numberwithin{table}{section}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-1.4em plus -.2em minus -.2em}{.62em}{\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.05em plus -.2em minus -.1em}{.40em}{\normalsize\bfseries}}
\renewenvironment{table}[1][]{\par\addvspace{.65em}\noindent\begin{minipage}{\linewidth}\def\@captype{table}}{\end{minipage}\par\addvspace{.65em}}
\long\def\@makecaption#1#2{\centering\small\textbf{#1}\quad #2\par\vspace{6pt}}
\makeatother
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\numberwithin{figure}{section}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{paper}

\newtheorem{example}[theorem]{Example}
\theoremstyle{paper}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fB}{\mathfrak B}
\newcommand{\cE}{\mathcal E}
\newcommand{\mul}{\mathsf T}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\tensorprod}{\boxtimes}

\begin{document}
\title{Integral Classes of Quadratic Catalysts\\Attaining All Determinantal Bounds}
\author{\LatinReferences Chunqing Liu\qquad Chuyu Liu}
\date{}
\maketitle
\begin{abstract}
For a fixed quadratic conversion at a prescribed denominator, we classify
the integral catalysts of minimum format that attain all determinantal
lower bounds at the three sites.
Under the splitting-denominator, coprimality, concentrated-valuation and
positive-deficit hypotheses of the minimum-width theorem, every such tensor has a common quadratic multiplier
order and is represented by a pair of invertible ideal classes. Exactness
is equivalent to a factorization of an explicit fractional ideal into three
integral invertible ideals with prescribed class squares. The proof permits
arbitrary rational mixing of the original and auxiliary coordinates and
constructs the three integer conversion matrices from every successful
factorization. A conductor bound makes the classification finite. We exhibit
a family with a unique exact class in genera of unbounded size and a Gaussian
genus of 324 genuinely locally feasible classes with exactly four globally
feasible classes. A nonnested-order example separates integral norm from
integrality of the conversion ideal.
\end{abstract}

\section{The classification problem}\label{sec:intro}
For one conversion over the Gaussian order of conductor 27,
there are 324 integral classes in a single genus. Every class permits
the conversion over every \(\Z_p\), with the same denominator and the
same auxiliary coefficients on both sides. Only four work over \(\Z\).
What distinguishes those four? The two input ideal classes must each
have square one. We derive this test from a classification that answers
the minimum-format question of \cite[Section~8]{P0} in the quadratic case
under the hypotheses below.

\subsection{Exact conversion and the standing hypotheses}
The three tensor sites are labelled. If a bilinear map is written as
\(f(e_a,e_b)=\sum_c T_{abc}e_c\), its coefficient tensor is
\(T=(T_{abc})\). The product \(\tensorprod\) groups corresponding sites,
and \(\oplus\) is a simultaneous direct sum at the three sites.
Fix a quadratic field \(M\), its maximal order \(S\), its fundamental
discriminant \(\Delta_M\), and conjugation \(x\mapsto\bar x\).
For \(a\ge1\) put \(O_a=\Z+aS\). Let
\(R=O_r=\Z[\theta]\), let \(0\ne\alpha\in R\), and assume
\(m=\Nm_{M/\Q}(\alpha)>0\). Multiplication on \(R\) has tensor
\(A_R\); the map \((x,y)\mapsto\alpha xy\) has tensor \(C_\alpha\).
Our task is
\begin{equation}\label{eq:task}
 X=A_R\oplus mA_R,\qquad Y=C_\alpha\oplus C_\alpha.
\end{equation}
For a positive integer \(D\), a nonzero integer tensor \(T\)
is an exact catalyst if there exist three integer square matrices
\(F_i\) on the paired sites such that
\begin{equation}\label{eq:conversion}
 (F_1\otimes F_2\otimes F_3)(X\tensorprod T)
       =D^3(Y\tensorprod T).
\end{equation}
The tuple \((T,F_1,F_2,F_3)\) is a witness. The same based tensor \(T\) occurs on both sides, with every
coefficient unchanged. The matrices may mix all original and auxiliary
indices. Their rational counterparts \(F_i/D\) have denominators dividing
\(D\), which need not be their least common denominator. In bilinear
coordinates the action is \(F_3f(F_1^{\mathsf t}u,F_2^{\mathsf t}v)\).
The width is the largest auxiliary site dimension. Write
\(s_i(T)\) for the rational rank of the \(i\)-th flattening and
\(\Delta_{i,j}(T)\) for the nonnegative gcd of its order-\(j\)
minors, with \(\Delta_{i,0}=1\). The successive ratios up to
\(j=s_i(T)\) form its Smith list. Two integral tensors of the same
format are equivalent if related by independent unimodular changes
at the three labelled sites.

Choose a positive splitting denominator \(H\) such that
\(HP^{-1}\in\operatorname{Mat}_2(S)\), where
\(P=\left(\begin{smallmatrix}1&\theta\\1&\bar\theta\end{smallmatrix}\right)\).
Throughout the paper assume
\begin{equation}\label{eq:hyp}
 \gcd(m,H)=1,\qquad HU\mid D,\qquad
 U=\prod_{p\mid m}p^{\lceil v_p(m)/6\rceil},\qquad
 W=\frac m{\gcd(m,D^3)}>1.
\end{equation}
At every \(p\mid W\), assume concentration: \(M\otimes\Q_p\)
is split and, with valuations normalized by \(v(p)=1\), the two valuations of \(\alpha\) are \(v_p(m)\) and \(0\).
Since \(p\mid m\) and \(\gcd(m,H)=1\), the matrix \(P\) is invertible over \(S_p=S\otimes\Z_p\). In particular its determinant \(\bar\theta-\theta\) is a unit in \(S_p\), so \(p\nmid r\) and \(p\nmid\Delta_M\). Thus \(p\) is good in the sense of \cite{P0}, and \(R\otimes\Z_p=S_p\).
Theorems 3.3 and 5.1 of \cite{P0} show that the minimum width is two,
that the catalyst of any witness with all three effective dimensions two
is rationally equivalent on its supports to multiplication in \(M\), and that the three Smith lists
\((1,W)\) are simultaneously attainable. We classify exactly those
\(2\times2\times2\) integer tensors with these lists that satisfy
\eqref{eq:conversion}.

\subsection{The three main statements}
For full lattices \(I,J,K\subset M\) with \(IJ\subseteq K\),
let \(IJ\) denote the additive span of the products. Write
\(\mul(I,J,K)\) for multiplication \(I\times J\to K\) in
chosen integer bases. A marked isomorphism fixes the rational
multiplication algebra \(M\); an unmarked isomorphism may also conjugate
all three lattices. We use the ordinary Picard group of invertible
fractional ideals modulo \(M^\times\), with no sign condition. Define
\begin{equation}\label{eq:ab}
 \fb=S\cap D^{-3}\alpha S,\qquad
 \fa=\fb\cap O_g\quad\text{if }\gcd(g,W)=1.
\end{equation}
Then \(\fb\bar\fb=WS\), its two conjugate supports are
disjoint and nonempty, and \(\fa\) is an invertible \(O_g\)-ideal
with norm \(W\).
\begin{theorem}[Compatible-lattice classification]\label{thm:classification}
Every exact catalyst in the class under consideration has, after
at most one global conjugation, a unique marked isomorphism class of the form
\begin{equation}\label{eq:triple}
 \mul(I,J,K),\qquad K=\fa^{-1}IJ,
 \qquad ([I],[J])\in\Pic(O_g)^2,
 \qquad \gcd(g,W)=1.
\end{equation}
All three multiplier orders are \(O_g\). Conversely every triple
in \eqref{eq:triple} is an integer tensor with the three Smith lists
\((1,W)\). Two such triples in the selected orientation are integrally
isomorphic if and only if their multiplier orders and their ordered pairs
of Picard classes agree. Actual exactness is the additional condition in
Theorem~\ref{thm:factorization}.
\end{theorem}
For a candidate fix \(O=O_g\) and set
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 T_0=RO=O_{\gcd(r,g)},\quad h=\lcm(r,g),\quad
 k=[T_0:O],\quad\chi=k(\theta-\bar\theta),\\
 L'=T_0L,\quad \mathfrak A=T_0\fa,\qquad
 \fB=\frac{D^3\alpha}{m\chi^3}\frac{\overline{\mathfrak A}}{\mathfrak A}.
 \end{gathered}
\end{equation}
Here \(\chi=\pm h\sqrt{\Delta_M}\). Quotients of ideals mean
products with inverse ideals. Initially \(\fB\) is a fractional invertible
\(T_0\)-ideal. The orders \(R\) and \(O\) need not be nested.
\begin{theorem}[Exact factorization criterion]\label{thm:factorization}
A candidate \eqref{eq:triple} implements \eqref{eq:conversion}
if and only if there are integral invertible \(T_0\)-ideals with
\begin{equation}\label{eq:factorization}
 \fB=\fB_1\fB_2\fB_3,
 \qquad [\fB_1]=[I']^{-2},\quad
 [\fB_2]=[J']^{-2},\quad [\fB_3]=[K']^2.
\end{equation}
The third class identity follows from the first two and the
product identity. Every successful factorization yields three integer
matrices returning the chosen coefficient tensor exactly. Necessity holds
for arbitrary coordinate mixing, without a prescribed block permutation.
\end{theorem}
\begin{theorem}[Finite classification and exact count]\label{thm:count}
Every exact candidate satisfies
\begin{equation}\label{eq:bound}
 m h^6|\Delta_M|^3\mid D^6.
\end{equation}
Let \(j:\Pic(O_g)\to\Pic(T_0)\) be extension of ideals and
\(F_g(x)=j(x)^{-2}\). If \(\fB\) is not integral, put
\(Z_{\fB}=\varnothing\). Otherwise let \(Z_{\fB}\) contain the distinct
pairs \(([\fB_1],[\fB_2])\) from all integral invertible factorizations
\(\fB=\fB_1\fB_2\fB_3\). The exact integral class set for \(O_g\) is
\begin{equation}\label{eq:class-set}
 (F_g\times F_g)^{-1}(Z_{\fB}),
\end{equation}
and its cardinality is
\begin{equation}\label{eq:count}
 |\ker F_g|^2\,
 \bigl|Z_{\fB}\cap(\im F_g)^2\bigr|.
\end{equation}
The permitted conductors and the factorizations can be enumerated
effectively. Taking the disjoint union over these conductors gives all
exact simultaneous-equality classes without repetitions.
\end{theorem}

\subsection{Relation to earlier work}
The rational rigidity, minimum width and determinantal lower bounds
are inputs from \cite{P0}. The denominator-spectrum and resource-width
questions in \cite{P1} are complementary. For the multiplication tensors
of the quadratic algebras \(\Z[u]/(u^2-u-a)\), \(a\in\Z_{\ge0}\),
\cite[Theorem~3.1]{P12} gives discriminant divisibility conditions
for the existence of a catalyst. Here we fix the denominator and
the optimal Smith data and ask which integral classes work. Smith normal form is classical
\cite[Section 2]{Stanley}, as are ideal classes, quadratic orders and
integral genera \cite{Milne,Lemmermeyer}. Bhargava's Theorems 11
and 12 relate cubes to balanced ideal triples and describe the projective
case \cite{Bhargava}. O'Dorney treats the equivalence relation for ideal
triples and proves invertibility over the multiplier order in the
quadratic case \cite[Corollary 4.3, Theorem 5.3]{ODorney}. Wood gives
parametrizations by balanced pairs and tensors \cite{Wood}. We prove the
quadratic lattice and isotopy statements needed here directly.
Marseglia's ideal-class and local-isomorphism algorithms supply
classical effective arithmetic \cite{Mar20,Mar25}. Integral ideals in
nonmaximal orders need not have the prime factorization properties of
Dedekind domains; the distinctions in \cite[Section 2]{KoppLagarias}
explain why our criterion enumerates actual integral invertible factors.
The simultaneous adelic comparison of \cite{OpenAI} concerns a different
conversion framework. No assertion here identifies its measurement
fibres with integral genera. Our additional statement is the exact
selection, for one fixed task, of the ideal-class pairs that admit an
integer conversion with the catalyst returned coefficient by coefficient.
The local-class gluing statement in \cite[Proposition 4.1]{Bronder}
constructs an integral representative in a rational tensor orbit with
prescribed local classes. At a prescribed denominator,
\cite[Theorem~4.1]{P2} characterizes existence of some global witness
by a common rational series for marked local witnesses. The auxiliary
dimensions can vary there. We fix the integral class of the returned
catalyst and test it by the ideal factorization above.

\section{Lattices and rational isotopies}
\label{sec:preliminaries}

For a full lattice \(L\subset M\), write
\(L_p=L\otimes\Z_p\), and define its multiplier order and trace dual by
\begin{equation}\label{eq:multiplier-dual}
 \mult(L)=(L:L)=\{a\in M:aL\subseteq L\},\qquad
 L^\vee=\{a\in M:\Tr(aL)\subseteq\Z\}.
\end{equation}
The multiplier ring is an order: multiplication by any of its
elements is an integer endomorphism of \(L\), so that element is integral,
and a sufficiently divisible multiple of \(S\) preserves \(L\).
Every quadratic order is \(O_g\) for a unique positive integer \(g\),
since \(S/\Z\) is free of rank one. All isomorphisms below preserve the
labels of the three sites.

\begin{lemma}[Rational isotopy]\label{lem:isotopy}
Let \(A\) be a nonzero finite-dimensional commutative unital
\(\Q\)-algebra. If rational linear isomorphisms satisfy
\(G_3(uv)=G_1(u)G_2(v)\), then there are
\(a,b\in A^\times\) and \(\sigma\in\Aut_\Q(A)\) such that
\begin{equation}\label{eq:isotopy-isomorphism}
 G_1=a\sigma,\qquad G_2=b\sigma,\qquad G_3=ab\sigma.
\end{equation}
More generally, let \(x,z\in A^\times\). Any rational linear
maps \(P,Q,V:A\to A\) satisfying
\begin{equation}\label{eq:weighted-bilinear}
 V\bigl(xP(u)Q(v)\bigr)=zuv\qquad(u,v\in A)
\end{equation}
are invertible and have the form
\begin{equation}\label{eq:weighted-normal-form}
 \begin{gathered}
 P=m_\lambda\sigma,\qquad Q=m_\mu\sigma,\qquad
 V=\sigma^{-1}m_c,\\
 \lambda\mu c=\frac{\sigma(z)}x,
 \end{gathered}
\end{equation}
where \(m_a\) denotes multiplication by \(a\), and
\(\lambda,\mu,c\in A^\times\).
\end{lemma}
\begin{proof}
Put \(a=G_1(1)\) and \(b=G_2(1)\). Setting one input equal
to one gives \(G_3=m_bG_1=m_aG_2\). These are isomorphisms, so
\(a,b\) are units. The map \(\sigma=(ab)^{-1}G_3\) is unital, and
substitution in the given identity shows that it is multiplicative.
This proves \eqref{eq:isotopy-isomorphism}. The argument below and this one apply without change over \(\Q_p\), including a split quadratic algebra.

In \eqref{eq:weighted-bilinear}, if \(P(u)=0\), then setting
\(v=1\) gives \(zu=0\), hence \(u=0\); similarly \(Q\) is
injective. Setting \(u=1\) shows that the image of \(V\) contains
\(zA=A\). Equal finite dimensions make all three maps invertible.
Apply the first assertion to
\(V^{-1}m_z(uv)=P(u)(xQ(v))\).
It gives \(P=m_\lambda\sigma\), \(Q=m_\mu\sigma\), and
\(V^{-1}m_z=m_{x\lambda\mu}\sigma\). Rearranging gives
\eqref{eq:weighted-normal-form}.
\end{proof}

\begin{lemma}[Quadratic lattices]\label{lem:quadratic-lattices}
Every full lattice in \(M\) is an invertible fractional ideal
of its multiplier order. Locally it is a scalar multiple of
\(\Z_p+p^eS_p\) for some \(e\ge0\). This includes ramified primes
and \(p=2\).
\end{lemma}
\begin{proof}
The maximal order \(S_p\) is a discrete valuation ring or a
product of two such rings. Thus \(S_pL_p\) is principal. Divide
\(L_p\) by one of its generators to obtain a lattice \(N\subseteq S_p\)
with \(S_pN=S_p\). In the field case \(N\) contains a unit, since
otherwise it generates an ideal in the maximal ideal. In the split case,
each projection of \(N\subseteq\Z_p^2\) contains a unit. The kernels
of the two coordinate reductions modulo \(p\) are proper additive
subgroups of \(N\). An additive group is not the union of two proper
subgroups: if neither of two elements chosen outside the respective
subgroups lies outside both, their sum does. Hence \(N\) contains an
element with both coordinates units. This argument remains valid at two.

Divide once more by such a unit. The resulting lattice lies
between \(\Z_p\) and \(S_p\). Choose a basis \(1,\omega\) of
\(S_p\). Its image in \(S_p/\Z_p\) is \(p^e\Z_p\) for some
\(e\ge0\). Subtracting the constant coordinate of a lift and dividing
its remaining coefficient by a unit gives
\begin{equation}\label{eq:local-order-form}
 L_p=u_pO(e),\qquad O(e)=\Z_p+p^eS_p,\qquad \mult(L_p)=O(e).
\end{equation}
Indeed \(O(e)\) is a ring containing one, so its multiplier
ring is itself. Let \(O=\mult(L)\) and \(L^{-1}=(O:L)\).
Colon ideals of finite lattices commute with localization, and
\eqref{eq:local-order-form} gives \((L^{-1})_p=u_p^{-1}O_p\).
Therefore \(LL^{-1}\) and \(O\) have the same localization at every
prime. Equality of full lattices can be tested locally, so \(LL^{-1}=O\).
\end{proof}

\begin{lemma}[Duality, norms and flattenings]
\label{lem:duality-norm-flattening}
Trace duality preserves multiplier orders. For an invertible
fractional ideal \(L\) of a quadratic order \(O\), the ideal
\(L\bar L\) is generated by a positive rational number. In particular,
conjugation acts by inversion on \(\Pic(O)\). The covolume norm of
invertible fractional ideals is multiplicative. For
\(T=\mul(I,J,K)\), the top determinantal divisors of the three
flattenings are
\begin{equation}\label{eq:flattening-indices}
 \Delta_{1,2}(T)=[I^\vee:JK^\vee],\quad
 \Delta_{2,2}(T)=[J^\vee:IK^\vee],\quad
 \Delta_{3,2}(T)=[K:IJ].
\end{equation}
\end{lemma}
\begin{proof}
The equivalence \(aL^\vee\subseteq L^\vee\) if and only if
\(aL\subseteq L\) follows from the trace pairing and
\((L^\vee)^\vee=L\). If \(L_p=u_pO_p\), then
\(L_p\bar L_p=\Nm(u_p)O_p\). Choose the positive rational number
whose valuation at each prime is \(v_p(\Nm(u_p))\); only finitely
many of these are nonzero. Its ratio with \(\Nm(u_p)\) is a
\(\Z_p\)-unit. The resulting principal ideal agrees locally with
\(L\bar L\) everywhere. This proves the assertion about conjugation.

More explicitly, for \(O=\Z[\omega]\) put
\(\delta=\omega-\bar\omega\). The traces of \(1/\delta\),
\(\omega/\delta\) and \(\omega^2/\delta\) are respectively
\(0,1,\Tr(\omega)\). The pairing matrix between the bases
\((1,\omega)\) and \((1/\delta,\omega/\delta)\) has determinant
\(-1\). Hence \(O^\vee=\delta^{-1}O\). Since \(OL=L\), testing
\(\Tr(xL)\subseteq\Z\) is equivalent to \(xL\subseteq O^\vee\).
Multiplication by \(L^{-1}\) now gives
\begin{equation}\label{eq:codifferent}
 L^\vee=O^\vee L^{-1}=\delta^{-1}L^{-1}.
\end{equation}

The norm \(\Nm_O(L)\) is the positive covolume ratio of
\(L\) to \(O\). Its valuation at \(p\) is the determinant valuation
of multiplication by \(u_p\). Products of local generators therefore
prove its multiplicativity. For an integral ideal this norm is its
positive integer index.

For the output flattening, the image lattice is generated by
all products \(ij\), hence is \(IJ\). For the first input, compose
multiplication by \(j\in J\) with a functional on \(K\). Under the
trace identification \(\operatorname{Hom}_\Z(K,\Z)=K^\vee\), the
resulting functional on \(I\) is represented by \(j\kappa\),
where \(\kappa\in K^\vee\). Thus the first image is \(JK^\vee\)
in \(I^\vee\), and the second is \(IK^\vee\) in \(J^\vee\).
The top determinantal divisor of a full-rank integer matrix equals the
index of its image. This proves \eqref{eq:flattening-indices}.
\end{proof}

\section{Equality and one global orientation}
\label{sec:equality}

\begin{lemma}[The deficit ideal]\label{lem:deficit-ideal}
At a prime \(p\mid W\), order the two factors of
\(S_p=\Z_p^2\) so that \(\alpha\) has positive valuation in the first.
If \(b=v_p(W)\), then
\begin{equation}\label{eq:deficit-local}
 \fb_p=p^b\Z_p\times\Z_p\quad(p\mid W),\qquad
 \fb_p=S_p\quad(p\nmid W).
\end{equation}
Consequently \(\fb\bar\fb=WS\), and
\(\fb\ne\bar\fb\). If \(\gcd(g,W)=1\), then
\(\fa=\fb\cap O_g\) is invertible, equals \(\fb_p\) over \(W\),
equals \(O_{g,p}\) elsewhere, and has norm \(W\).
\end{lemma}
\begin{proof}
At a deficit prime the valuations of \(D^{-3}\alpha\) are
\(v_p(m)-3v_p(D)=b\) and \(-3v_p(D)\). Intersection with \(S_p\)
replaces negative valuations by zero, giving the first formula.
At every other prime, each nonnegative normalized conjugate valuation
of \(\alpha\) is at most their sum \(v_p(m)\le3v_p(D)\).
This gives the second formula. The two supports are disjoint and nonempty
because \(W>1\). The order \(O_g\) is maximal at primes dividing
\(W\). Contraction therefore has the displayed local description and
is locally principal over \(O_g\); local inverses give invertibility.
Its local indices multiply to \(W\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
By the rational rigidity in \cite[Theorem 3.3]{P0}, choose a
rational multiplication presentation \(T=\mul(I,J,K)\) with
\(IJ\subseteq K\). This choice imposes no extra integral structure on
the lattices. We first recover that structure from exactness and the
three optimal indices.

In detail, the three full flattening ranks let us identify the
ambient rational spaces with their supports. Write the rational
bilinear law as \(C^{-1}(Au\cdot Bv)\) with \(A,B,C\) rational
linear isomorphisms to \(M\). Take the images of the three standard
integer lattices under \(A,B,C\), respectively. The images of their
standard bases give the original coefficient array, and its integrality
gives \(IJ\subseteq K\).

Evaluation identifies \(M\otimes_\Q M\) with \(M^2\).
For any full lattice \(L\), the image of \(R\otimes L\) is
\begin{equation}\label{eq:evaluation-lattice}
 \cE_L=\{(u+\theta v,u+\bar\theta v):u,v\in L\}\subset M^2.
\end{equation}
In the two outer blocks the full rational algebra is \(M^4\).
In the order \(0+,0-,1+,1-\), its weights are
\begin{equation}\label{eq:four-component-weights}
 x=(1,1,m,m),\qquad
 z=D^3(\alpha,\bar\alpha,\alpha,\bar\alpha).
\end{equation}
The exact tensor equation becomes
\eqref{eq:weighted-bilinear}, with backward input maps and a forward
output map. Lemma~\ref{lem:isotopy} applies to these arbitrary rational
linear maps. An automorphism of \(M^4\) permutes its four primitive
field factors and on each applies identity or conjugation. Thus every
rational mixing has already been included before any matching is deduced.

To fix the direction of the permutation, for each source
component \(a\) write
\(\sigma(u)_a=\gamma_a(u_{\pi(a)})\).
The four coordinate idempotents are precisely the nonzero primitive
idempotents, so \(\pi\) is a bijection and each \(\gamma_a\) is a
single rational field automorphism. On that component both backward
inputs use \(\gamma_a\), whereas the forward output is
\(v_a\mapsto\gamma_a^{-1}(c_av_a)\) in target component \(\pi(a)\).
In particular all these choices precede localization.

Fix \(p\mid W\), put \(b=v_p(W)>0\), and use
Lemma~\ref{lem:quadratic-lattices} to write
\begin{equation}\label{eq:equality-local-lattices}
 \begin{gathered}
 I_p=uO(i),\quad J_p=vO(j),\quad K_p=wO(\kappa),\\
 O(a)=\Z_p+p^aS_p,\qquad d=uv/w,\qquad q_0=\min(i,j).
 \end{gathered}
\end{equation}
Here \(O(i)O(j)=O(q_0)\). Product inclusion gives
\(dO(q_0)\subseteq O(\kappa)\), in particular \(d\in O(\kappa)\).
Since \(R_p=S_p\), each evaluation projection in
\eqref{eq:evaluation-lattice} is \(S_pL_p\).

Choose one fixed heavy source component of the global
automorphism in \eqref{eq:weighted-normal-form}. Let \(\gamma\)
be its field automorphism, let \(\tau\) be the original-field embedding
of its assigned target component, and put \(\eta=\gamma\circ\tau\).
Denote its three scalars by \(\lambda,\mu,c\). Projection of the
integral maps gives
\begin{equation}\label{eq:equality-normalized-maps}
 \lambda\gamma(uS_p)\subseteq uS_p,\quad
 \mu\gamma(vS_p)\subseteq vS_p,\quad
 cwS_p\subseteq\gamma(wS_p).
\end{equation}
Multiplying these inclusions, and using
\(\lambda\mu c=D^3\eta(\alpha)/m\), yields
\begin{equation}\label{eq:normalized-heavy-inclusion}
 \frac{D^3\eta(\alpha)}m\,
 \frac{\gamma(dS_p)}{dS_p}\subseteq S_p.
\end{equation}
At the factor where \(\eta(\alpha)\) is a unit, the scalar
outside the ideal quotient has valuation \(-b\). Hence \(\gamma\)
is conjugation. Let \(s,t\) be the valuations of \(d\) on the positive
and unit factors of \(\eta(\alpha)\), respectively. Then
\(s-t\ge b\). Because \(d\in O(\kappa)\), its two coordinates
are congruent modulo \(p^\kappa\). They have different valuations;
their difference has valuation \(t\), so \(t\ge\kappa\).

The output index in \eqref{eq:flattening-indices} is
\(p^{s+t+q_0-\kappa}\). Its prescribed value is \(p^b\). Consequently
\begin{equation}\label{eq:equality-index-chain}
 b=(s-t)+2t+q_0-\kappa\ge b+\kappa+q_0.
\end{equation}
It follows that \(\kappa=q_0=0\). The equality then forces
\(t=0\) and \(s=b\). Now \(K_p=wS_p\), and the trace pairing
makes the split maximal order self-dual. Since
\([O(i)^\vee:S_p]=p^i\), the two input indices are
\begin{equation}\label{eq:equality-input-indices}
 [I_p^\vee:J_pK_p^\vee]=p^{b+i},\qquad
 [J_p^\vee:I_pK_p^\vee]=p^{b+j}.
\end{equation}
Both are \(p^b\), hence \(i=j=0\). Thus all three
multiplier orders are maximal over \(W\), and the relative
maximal-order ideal has exponent \(b\) on the \(\eta(\alpha)\)-factor
and zero on the other.

The chosen heavy rational component has fixed global
automorphisms \(\gamma,\eta\). The preceding argument at every
\(p\mid W\) therefore uses the same orientation. The other heavy
component must agree: at any deficit prime the opposite choice would
require both \(s-t\ge b\) and \(t-s\ge b\). Only at this point do we
make, if necessary, one global conjugation of the auxiliary
multiplication presentation, so that its relative ideal has the
orientation of \(\fb\) in \eqref{eq:ab}. This does not change the
underlying integer tensor; it changes its identification with \(M\).

At a prime not dividing \(W\), all three indices are one.
Hence locally
\begin{equation}\label{eq:equality-unit-images}
 IJ=K,\qquad JK^\vee=I^\vee,\qquad IK^\vee=J^\vee.
\end{equation}
A multiplier of either factor is a multiplier of its product.
Together with preservation of multiplier orders under trace duality,
these three identities force
\(\mult(I_p)=\mult(J_p)=\mult(K_p)\).
The same equality was already proved over \(W\). The common global
order is therefore some \(O_g\), with \(\gcd(g,W)=1\).
Lemma~\ref{lem:quadratic-lattices} makes all three lattices invertible
over it. Their relative ideal \(IJK^{-1}\) is \(\fb_p\) over
\(W\) and \(O_{g,p}\) elsewhere. Lemma~\ref{lem:deficit-ideal}
identifies it with \(\fa\), proving \eqref{eq:triple}.

Conversely, take a triple in \eqref{eq:triple}.
Away from \(W\), local generators identify its multiplication tensor
with unital multiplication on \(O_{g,p}\). Every flattening of that
tensor is onto: the output contains products with one, and for either
input multiplication by one supplies the identity matrix. Over
\(p\mid W\), local generators and the two split idempotents give the
diagonal tensor with weights \(1,p^{v_p(W)}\), up to units.
Thus the three local Smith lists are those of \((1,W)\) at every
prime, and the global lists are \((1,W)\). Product inclusion follows
from the integrality of \(\fa\).

It remains to prove uniqueness. By Lemma~\ref{lem:isotopy},
an integral tensor isomorphism between two multiplication presentations
extends rationally to
\begin{equation}\label{eq:triple-isomorphism}
 (I,J,K)=(a_0\sigma I_1,\ b_0\sigma J_1,\ a_0b_0\sigma K_1),
 \quad a_0,b_0\in M^\times,\quad \sigma\in\Aut_\Q(M).
\end{equation}
It preserves the multiplier order and sends the relative ideal
of the second triple to its \(\sigma\)-image. In the selected
orientation both relative ideals are \(\fa\). Since
\(S\fa=\fb\ne\bar\fb\), the automorphism \(\sigma\) must be
identity. Thus the ordered Picard pairs agree. Conversely, equality
of those two classes supplies \(a_0,b_0\), and the prescribed relation
\(K=\fa^{-1}IJ\) supplies the third equality in
\eqref{eq:triple-isomorphism}. It yields an integral tensor
isomorphism. There is no further conjugation quotient in the selected
orientation, and different multiplier orders cannot represent the same
class. This completes the proof.
\end{proof}

\section{The discriminant and the three orders}
\label{sec:discriminant}

The multiplier order of a candidate is not the quadratic order
associated with its cube discriminant. We record the distinction
directly, without a projective-cube hypothesis. For any one site of a
\(2\times2\times2\) tensor, let \(M_0,M_1\) be its two matrix slices
and form the binary quadratic polynomial
\(-\det(xM_0+yM_1)\). Its content is the positive greatest common
divisor of its coefficients. The three such polynomials have a common
discriminant, denoted \(\operatorname{Disc}(T)\).

For completeness, write the eight entries in lexicographic
order as \(a,b,c,d,e,f,g,h\). Expanding each of the three
discriminants gives the same polynomial
\begin{equation}\label{eq:cube-discriminant-polynomial}
 \begin{aligned}
 \operatorname{Disc}(T)={}&a^2h^2+b^2g^2+c^2f^2+d^2e^2\\
 &-2(abgh+acfh+adeh+bcfg+bdeg+cdef)\\
 &+4(adfg+bceh).
 \end{aligned}
\end{equation}
A coefficient change by \(A_1,A_2,A_3\in\GL_2(\Q)\)
changes the discriminant by
\begin{equation}\label{eq:cube-discriminant-covariance}
 \operatorname{Disc}\bigl((A_1\otimes A_2\otimes A_3)T\bigr)
 =\det(A_1)^2\det(A_2)^2\det(A_3)^2\operatorname{Disc}(T).
\end{equation}
Indeed the matrix at the chosen site changes the two variables
of its determinant polynomial, while the other two matrices multiply
that polynomial by the product of their determinants. The
discriminant of a binary quadratic polynomial scales by the square
of that scalar and by the square of the variable-change determinant.
Over \(\Z_p\), unimodular changes also preserve the content ideal.

\begin{proposition}[Discriminant and content]
\label{prop:cube-discriminant}
For every candidate \(T=\mul(I,J,\fa^{-1}IJ)\) with
multiplier order \(O_g\), all three determinant polynomials have
content \(W\), and
\begin{equation}\label{eq:cube-discriminant}
 \operatorname{Disc}(T)=W^2\disc(O_g)=(gW)^2\Delta_M.
\end{equation}
Thus its associated quadratic order is \(O_{gW}\).
Because \(W>1\), the cube is nonprojective.
\end{proposition}
\begin{proof}
Write \(O_g=\Z[\omega]\), with
\(\omega^2=t_0\omega-n_0\). The output slices of unital order
multiplication and their determinant polynomial are
\begin{equation}\label{eq:order-multiplication-pencil}
 \begin{gathered}
 M_0=\begin{pmatrix}1&0\\0&-n_0\end{pmatrix},\qquad
 M_1=\begin{pmatrix}0&1\\1&t_0\end{pmatrix},\\
 -\det(xM_0+yM_1)=n_0x^2-t_0xy+y^2.
 \end{gathered}
\end{equation}
Its discriminant is \(t_0^2-4n_0=\disc(O_g)\).
Let \(A,B,C\) have as columns the chosen bases of \(I,J,K\)
in the fixed basis of \(O_g\). The coefficient change from unital
order multiplication is \(A^{\mathsf t},B^{\mathsf t},C^{-1}\).
Consequently \eqref{eq:cube-discriminant-covariance} gives
\begin{equation}\label{eq:cube-covolume-formula}
 \begin{gathered}
 \operatorname{Disc}(T)
 =\left(\frac{\det A\det B}{\det C}\right)^2\disc(O_g),\\
 \left|\frac{\det A\det B}{\det C}\right|
 =\frac{\Nm_{O_g}(I)\Nm_{O_g}(J)}{\Nm_{O_g}(K)}
 =\Nm_{O_g}(\fa)=W.
 \end{gathered}
\end{equation}
Here the norm identity follows from
\(K=\fa^{-1}IJ\) and Lemma~\ref{lem:duality-norm-flattening}.
This proves \eqref{eq:cube-discriminant}.

To compute contents, use the local descriptions in the proof of
Theorem~\ref{thm:classification}. At \(p\mid W\), the diagonal tensor
of weights \(1,p^{v_p(W)}\) has, at each site, determinant polynomial
equal up to a unit to \(p^{v_p(W)}xy\). Away from \(W\), unital
multiplication on \(O_{g,p}\) has primitive determinant polynomials.
For the output this follows from the coefficient \(1\) of \(y^2\)
in \eqref{eq:order-multiplication-pencil}. For either input, one
slice is the identity matrix, so the coefficient of its squared
variable is a unit. Content is preserved by local unimodular tensor
changes, proving that the global content is exactly \(W\) at all
three sites. The discriminant \((gW)^2\Delta_M\) determines the
quadratic order \(O_{gW}\), as claimed.
\end{proof}

The three roles are therefore separate: \(O_r\) is the task
order, \(O_g\) is the common multiplier order of the candidate, and
\(O_{gW}\) is the order associated with the cube discriminant.
The Picard pairs in Theorem~\ref{thm:classification} were obtained from
the multiplier order after proving equality and invertibility.
They do not follow by applying the projective part of a cube
classification to the nonprojective cube in
Proposition~\ref{prop:cube-discriminant}.

\section{The exact ideal-factorization criterion}
\label{sec:factorization}

\subsection{The evaluation lattice for arbitrary conductors}

\begin{lemma}[Projections and axis intersections]
\label{lem:evaluation-axes}
Let \(L\) be an invertible \(O=O_g\)-ideal and use the
parameters in \eqref{eq:parameters}. Each coordinate projection of
\(\cE_L\) in \eqref{eq:evaluation-lattice} is \(L'=T_0L\).
Its intersections with the coordinate axes are
\begin{equation}\label{eq:evaluation-axes}
 \cE_L\cap(M\times\{0\})=\chi L'\times\{0\},\qquad
 \cE_L\cap(\{0\}\times M)=\{0\}\times\chi L'.
\end{equation}
In particular the factor \(k=[T_0:O]\) in
\(\chi=k(\theta-\bar\theta)\) is required even when \(R,O\)
are not nested.
\end{lemma}
\begin{proof}
The product of the two quadratic orders is
\(RO=\Z+\gcd(r,g)S\): multiplication gives containment in this
order, and an integer linear combination of \(r\) and \(g\) gives
the reverse containment. Since \(OL=L\), each projection is
\(L+\theta L=RL=T_0L\).

To kill the second coordinate in
\eqref{eq:evaluation-lattice}, one must have
\(u=-\bar\theta v\) with \(v\in L\) and \(\bar\theta v\in L\).
As \(\theta+\bar\theta\in\Z\), this is equivalent to
\(v\in(L:R)\). Stability under \(O\) gives
\((L:R)=(L:T_0)\). Invertibility of \(L\) gives
\begin{equation}\label{eq:evaluation-colon}
 (L:R)=(L:T_0)=L(O:T_0)=kT_0L.
\end{equation}
For the middle equality, if \(xT_0\subseteq L\), multiply
by \(L^{-1}\) to obtain \(xL^{-1}\subseteq(O:T_0)\);
multiplying back by \(L\) proves the required containment.
The reverse containment is immediate. For the last equality,
write \(T_0=\Z+\Z\omega\) and \(O=\Z+kT_0\).
An element \(a+kb\omega\in O\) remains in \(O\) after
multiplication by \(\omega\) only if \(k\mid a\).
Thus \((O:T_0)=kT_0\).

The surviving coordinate is
\((\theta-\bar\theta)v\), which proves the first axis formula.
Killing the first coordinate gives its negative and proves the second.
Finally \(\theta-\bar\theta=\pm r\sqrt{\Delta_M}\) and
\(k=g/\gcd(r,g)\); hence
\(\chi=\pm\lcm(r,g)\sqrt{\Delta_M}\), consistently with
\eqref{eq:parameters}.
\end{proof}

We shall use the following identities, checked at every
prime from the definition of \(\fa\):
\begin{equation}\label{eq:extended-relative-ideal}
 \mathfrak A=\fb\cap T_0,\qquad S\mathfrak A=\fb,\qquad
 K'=\mathfrak A^{-1}I'J'.
\end{equation}
Both \(R\) and \(O\) are maximal over \(W\), and
\(\fa\) is the unit ideal elsewhere. This proves the first
identity; the others follow by extension. In general
\(\mathfrak A\) is not the same embedded lattice as \(\fb\).

\subsection{Necessity}

\begin{proof}[Proof of Theorem~\ref{thm:factorization}: necessity]
Assume that the candidate is exact. Apply
Lemma~\ref{lem:isotopy} to its full rational equation, with weights
\eqref{eq:four-component-weights}. On a heavy source component,
use the notation \(\gamma,\tau,\eta=\gamma\circ\tau\)
from the proof of Theorem~\ref{thm:classification}.
Surjectivity of the evaluation projections and integrality of the
three maps imply
\begin{equation}\label{eq:projected-heavy-inclusions}
 \lambda\gamma(I')\subseteq I',\qquad
 \mu\gamma(J')\subseteq J',\qquad
 cK'\subseteq\gamma(K').
\end{equation}
All the ideals are invertible over \(T_0\).
Multiplying their quotients and using
\eqref{eq:extended-relative-ideal} gives
\begin{equation}\label{eq:projected-heavy-product}
 \frac{D^3\eta(\alpha)}m\,
 \frac{\gamma(\mathfrak A)}{\mathfrak A}\subseteq T_0.
\end{equation}
At a deficit prime, the scalar has negative valuation on
the unit factor of \(\eta(\alpha)\). Thus \(\gamma\) must be
conjugation. The candidate already has the selected orientation
\(\mathfrak A_p=\fb_p\). If \(\eta\) were conjugation,
the left side would have valuation \(-2v_p(W)\) on the
\(\alpha\)-positive factor. Hence \(\eta\) is identity.
It follows that \(\tau\) is the minus embedding. Both heavy
components therefore receive the two minus target components,
which lie in different outer blocks. The ordinary source components
receive the two plus target components. This deduction applies to
every rational coordinate mixing.

Vary the two target input blocks independently. Setting
one to zero makes the image in the heavy source evaluation block
lie on a coordinate axis. By Lemma~\ref{lem:evaluation-axes},
this strengthens the first two inclusions of
\eqref{eq:projected-heavy-inclusions}. For the output, set the
ordinary source block to zero. Each target block then has one
possibly nonzero heavy coordinate and one zero ordinary coordinate.
The heavy source coordinates need not be independent, but each
projection is onto \(K'\); hence the same axis argument applies.
Choosing either heavy component gives
\begin{equation}\label{eq:axis-heavy-inclusions}
 \lambda\overline{I'}\subseteq\chi I',\qquad
 \mu\overline{J'}\subseteq\chi J',\qquad
 cK'\subseteq\chi\overline{K'}.
\end{equation}
For the last inclusion conjugation initially gives
\(\bar\chi\), but \(\bar\chi=-\chi\), so it defines the same
lattice. Define
\begin{equation}\label{eq:heavy-factor-ideals}
 \fB_1=\frac{\lambda}{\chi}\frac{\overline{I'}}{I'},\qquad
 \fB_2=\frac{\mu}{\chi}\frac{\overline{J'}}{J'},\qquad
 \fB_3=\frac{c}{\chi}\frac{K'}{\overline{K'}}.
\end{equation}
By \eqref{eq:axis-heavy-inclusions}, these are integral
invertible \(T_0\)-ideals. The relative-ideal identity gives
\begin{equation}\label{eq:relative-ideal-cancellation}
 \begin{gathered}
 \frac{\overline{I'}}{I'}\frac{\overline{J'}}{J'}
 \frac{K'}{\overline{K'}}
 =\frac{\overline{\mathfrak A}}{\mathfrak A},\\
 \fB_1\fB_2\fB_3
 =\frac{D^3\alpha}{m\chi^3}
     \frac{\overline{\mathfrak A}}{\mathfrak A}
 =\fB.
 \end{gathered}
\end{equation}
Conjugation inverts \(\Pic(T_0)\) by
Lemma~\ref{lem:duality-norm-flattening}. Therefore the classes of
\eqref{eq:heavy-factor-ideals} are those in
\eqref{eq:factorization}. Moreover
\begin{equation}\label{eq:third-class-redundancy}
 [\fB]=[\mathfrak A]^{-2},\qquad
 [\fB][I']^2[J']^2
 =[\mathfrak A]^{-2}[I']^2[J']^2=[K']^2.
\end{equation}
The third class identity follows from the first two and the
product identity, as asserted.
\end{proof}

\subsection{Constructing the integral maps}

\begin{proof}[Proof of Theorem~\ref{thm:factorization}: sufficiency]
Suppose \eqref{eq:factorization} holds. The class identities
provide nonzero scalars \(\lambda,\mu,c\in M\) for which
\eqref{eq:heavy-factor-ideals} holds. Multiplying these equalities
shows that the principal ideals generated by
\(\lambda\mu c\) and \(D^3\alpha/m\) agree. Their ratio is a
unit of \(T_0\). Multiply \(c\) by the inverse of that unit.
The factor ideals and their inclusions are unchanged, and now
\begin{equation}\label{eq:heavy-exact-scalar}
 \lambda\mu c=\frac{D^3\alpha}{m}.
\end{equation}
Put
\begin{equation}\label{eq:ordinary-output-scalar}
 c_0=\frac{D^3\alpha}{\chi^2}.
\end{equation}
In the ordering \(0+,0-,1+,1-\), define rational maps
on \(M^4\) by
\begin{equation}\label{eq:constructed-rational-maps}
 \begin{aligned}
 P(u)&=(\chi u_{0,+},\chi u_{1,+},
                \lambda\bar u_{0,-},\lambda\bar u_{1,-}),\\
 Q(u)&=(\chi u_{0,+},\chi u_{1,+},
                \mu\bar u_{0,-},\mu\bar u_{1,-}),\\
 V(v)&=(c_0v_{0,+},\bar c\,\bar v_{1,+},
                c_0v_{0,-},\bar c\,\bar v_{1,-}).
 \end{aligned}
\end{equation}
Thus the ordinary components are matched to the plus targets
by identity, and the heavy components to the minus targets by
conjugation. These formulas use the same three heavy scalars on both
heavy components. Direct componentwise multiplication gives
\begin{equation}\label{eq:constructed-weighted-identity}
 \begin{aligned}
 V\bigl(xP(u)Q(v)\bigr)
 &=D^3\bigl(\alpha u_{0,+}v_{0,+},
       \bar\alpha u_{0,-}v_{0,-},
       \alpha u_{1,+}v_{1,+},
       \bar\alpha u_{1,-}v_{1,-}\bigr)\\
 &=zuv.
 \end{aligned}
\end{equation}
For the ordinary coordinates this uses
\(c_0\chi^2=D^3\alpha\); for the heavy coordinates it uses
\(m\overline{\lambda\mu c}=D^3\bar\alpha\).
Thus the full rational equality, including all mixed zero
coefficients, is established.

We next prove that these maps are integral in the original
lattice bases. The integrality of the three factor ideals gives
\eqref{eq:axis-heavy-inclusions}. Each heavy input image therefore
lies in the corresponding axis lattice. Each ordinary input image
does so because its scalar is \(\chi\). For the output, the heavy
image satisfies
\begin{equation}\label{eq:constructed-heavy-output}
 \bar c\,\overline{K'}\subseteq\bar\chi K'=\chi K'.
\end{equation}
For the ordinary output, the required inclusion is
\(c_0K'\subseteq\chi K'\). It follows from
\begin{equation}\label{eq:ordinary-output-integrality}
 \frac{D^3\alpha}{\chi^3}T_0
 =\fB\,\frac{m\mathfrak A}{\overline{\mathfrak A}}
 \subseteq T_0.
\end{equation}
Indeed \(\fB\) is integral. The second factor is also
integral: outside \(W\), \(\mathfrak A_p=T_{0,p}\);
over \(p\mid W\), its two valuations are
\(v_p(m)+v_p(W)\) and \(v_p(m)-v_p(W)\), both nonnegative.
This proves \eqref{eq:ordinary-output-integrality}.

By Lemma~\ref{lem:evaluation-axes}, the sums of these
axis images belong to the actual evaluation lattices. Consequently
\(P\) preserves \(\cE_I\oplus\cE_I\), \(Q\) preserves
\(\cE_J\oplus\cE_J\), and \(V\) preserves
\(\cE_K\oplus\cE_K\), with the source and target directions
specified above. Pulling back through the evaluation isomorphisms
gives integer matrices \(P_{\Z},Q_{\Z},V_{\Z}\) in the chosen
bases of the task and catalyst lattices. In particular this step
uses the full axis lattice \(\chi L'\), including every conductor
prime, rather than merely the maximal-order normalization.

Explicitly, for each original basis vector in each outer block,
apply evaluation, the indicated map in
\eqref{eq:constructed-rational-maps}, and then, in each resulting
block, apply
\begin{equation}\label{eq:inverse-evaluation}
 (s,t)\longmapsto
 \left(\frac{\theta t-\bar\theta s}{\theta-\bar\theta},
       \frac{s-t}{\theta-\bar\theta}\right).
\end{equation}
The two entries are in \(L\) by the lattice inclusion just proved.
Their coordinates in the original basis of \(L\), concatenated over
the two blocks, are a column of the required matrix. This builds all
eight columns for each site. Set
\begin{equation}\label{eq:constructed-coefficient-matrices}
 F_1=P_{\Z}^{\mathsf t},\qquad
 F_2=Q_{\Z}^{\mathsf t},\qquad F_3=V_{\Z}.
\end{equation}
The bilinear identity \eqref{eq:constructed-weighted-identity}
in the original bases is exactly \eqref{eq:conversion}.
The tensor on the right is the original chosen coefficient tensor
\(\mul(I,J,K)\), with no residual scalar or change of basis.
Hence the construction returns the catalyst coefficient by coefficient.
All steps are effective rational linear algebra once scalar witnesses
for the ideal-class identities have been chosen. This proves
sufficiency and completes Theorem~\ref{thm:factorization}.
\end{proof}

\section{Finite conductors and the exact class count}
\label{sec:enumeration}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Use the positive covolume norm relative to \(T_0\).
Lemma~\ref{lem:duality-norm-flattening} gives multiplicativity.
Conjugation preserves covolume, so
\(\Nm_{T_0}(\overline{\mathfrak A}/\mathfrak A)=1\).
Since \(|\Nm(\chi)|=h^2|\Delta_M|\) and
\(\Nm(\alpha)=m>0\), we obtain
\begin{equation}\label{eq:conversion-ideal-norm}
 \Nm_{T_0}(\fB)
 =\left|\Nm_{M/\Q}\!\left(\frac{D^3\alpha}{m\chi^3}\right)\right|
 =\frac{D^6}{m h^6|\Delta_M|^3}.
\end{equation}
An integral factorization makes \(\fB\) an integral
ideal. Its norm is then its positive integer index, proving
\eqref{eq:bound}. This implication cannot be reversed: the
integrality of the rational number in
\eqref{eq:conversion-ideal-norm} does not imply
\(\fB\subseteq T_0\). The latter containment is tested separately.

The bound gives an explicit finite conductor range.
For every prime it requires
\begin{equation}\label{eq:conductor-valuation-bound}
 6\max\{v_p(r),v_p(g)\}
       +v_p(m)+3v_p(|\Delta_M|)\le6v_p(D).
\end{equation}
In particular every prime dividing \(g\) divides \(D\),
and all its exponents are bounded. Enumerate the positive integers
\(g\) satisfying \eqref{eq:conductor-valuation-bound} and
\(\gcd(g,W)=1\). For each, compute \(T_0,\mathfrak A,\fB\)
as exact lattices. Reject \(g\) if \(\fB\) is not integral.

Suppose now that \(\fB\) is integral. In any integral
factorization, each factor contains the product, so
\begin{equation}\label{eq:finite-factor-interval}
 \fB\subseteq\fB_i\subseteq T_0\qquad(1\le i\le3).
\end{equation}
The quotient \(T_0/\fB\) is a finite abelian group.
Enumerate its additive subgroups and take their inverse images in
\(T_0\). Retain those stable under multiplication by a basis of
\(T_0\). These are exactly the ideals in
\eqref{eq:finite-factor-interval}. For each retained ideal \(C\),
compute \((T_0:C)\) and test
\(C(T_0:C)=T_0\); this is an exact invertibility test.
Finally test the products of triples of retained invertible ideals.
This finite procedure enumerates precisely the integral invertible
factorizations of \(\fB\), without requiring unique factorization
of ideals at conductor primes.

Here are details of one finite construction of the class
groups. The more general ideal algorithms of \cite{Mar20,Mar25}
may also be used. Work with \(A=O_g\) or \(T_0\). A class has an
integral invertible representative \(L\) after clearing denominators.
Its Minkowski lattice has covolume
\(\sqrt{|\disc A|}\Nm_A(L)\) in the real case and half this value
in real and imaginary coordinates in the imaginary case. Apply the
convex body theorem \cite{Milne} to the square of half-side
\(\sqrt{2\operatorname{covol}(L)}\). Its area exceeds four times
the covolume. The product of the two real coordinates in absolute
value, or the sum of their squares in the imaginary case, gives
a nonzero \(z\in L\) satisfying
\begin{equation}\label{eq:small-class-representative}
 [A:zL^{-1}]=\frac{|\Nm_{M/\Q}(z)|}{\Nm_A(L)}
 \le 2\sqrt{|\disc A|}.
\end{equation}
Here \(zL^{-1}\subseteq A\) represents the inverse class.
Inversion permutes the classes. Enumerate the sublattices up to this
index by Hermite normal form and apply the stability and inverse
tests above. This proves finiteness and gives a list meeting every class.

For a fractional invertible ideal \(C\), a generator is exactly
an element \(z\in C\) with \(|\Nm(z)|=\Nm_A(C)\), by containment
and equality of covolumes. In the imaginary case this is a bounded
lattice search. In the real case find a unit \(\varepsilon\in A\)
with \(|\varepsilon_1|>1\) in the first embedding. Such a unit
exists by the unit theorem for the maximal order, since some positive
power of a unit is one modulo the conductor. Enumeration with
\(|\Nm(\varepsilon)|=1\) therefore terminates. Multiplying a
putative generator by a power of \(\varepsilon\) arranges
\(1\le |z_1|<|\varepsilon_1|\), whence
\(|z_2|\le\Nm_A(C)\). Again the search is bounded. Testing
\(C=IJ^{-1}\) decides equality of classes and supplies the scalar
when they agree. Products and inverses of representatives, followed by
this test, give the group tables.

Finally form \(T_0 I\) from the products of basis elements and
look up its class by the same procedure. Extension respects products
and scalar multiples, and
\((T_0 I)(T_0 I^{-1})=T_0\). This constructs the homomorphism \(j\)
and hence \(F_g\). Applying the class test to the first two factors
of each retained triple and removing repetitions gives \(Z_{\fB}\).
No complexity bound is needed.

By Theorem~\ref{thm:classification}, candidate classes for
this order are exactly \(\Pic(O_g)^2\).
The first two conditions of Theorem~\ref{thm:factorization}
say precisely that their image under \(F_g\times F_g\) lies in
\(Z_{\fB}\), and the third condition then follows.
This proves \eqref{eq:class-set}, including the empty case when
\(\fB\) is not integral. Every fiber of \(F_g\) over its image
is a coset of \(\ker F_g\). Hence every fiber of
\(F_g\times F_g\) over \((\im F_g)^2\) has
\(|\ker F_g|^2\) elements. Summing those fiber sizes proves
\eqref{eq:count}. Different factorizations producing the same
ordered class pair are counted only once.

Finally, Theorem~\ref{thm:classification} proves that distinct
multiplier orders yield disjoint tensor class sets and that fixing
the actual deficit ideal removes the one possible global
conjugation. Thus the sum over the finite conductor range gives
every exact simultaneous-equality class exactly once.
For each successful pair, the construction in
\eqref{eq:constructed-rational-maps}--\eqref{eq:constructed-coefficient-matrices}
returns its integer conversion matrices. This completes the
effective classification and the proof.
\end{proof}

\section{Arithmetic applications}\label{sec:applications}

The following examples use the factorization criterion to separate
local feasibility from global exactness. We first record explicitly why a
local tensor isomorphism transports a conversion. Suppose that over
\(\Z_p\) two catalysts satisfy
\(\widetilde T=(G_1\otimes G_2\otimes G_3)T\), with
\(G_i\in\GL_2(\Z_p)\). If \(F_i\) implement a conversion for \(T\), put
\begin{equation}\label{eq:app-local-transport}
 A_i=1_4\otimes G_i,\qquad
 \widetilde F_i=A_iF_iA_i^{-1}\quad(1\le i\le3).
\end{equation}
The matrices \(\widetilde F_i\) are integral over \(\Z_p\);
substituting in \eqref{eq:conversion} gives the same equation with
\(\widetilde T\). Thus membership in the integral genus of one exact
catalyst gives actual local exact conversions at every prime. This
observation will be used with the denominator \(D\) unchanged.

\begin{lemma}[Exhaustion of the integral genus]
\label{lem:app-genus-exhaustion}
Let \(O\) be a quadratic order in \(M\), and let
\(\fa_0\) be an integral invertible \(O\)-ideal supported on a
nonempty finite set \(\mathcal P\) of split rational primes
at which \(O\) is maximal. Suppose that at each \(p\in\mathcal P\)
its two exponents are \(b_p>0\) and zero.
The genus of \(\mul(O,O,\fa_0^{-1})\), defined using
\(\GL_2(\Z_p)^3\)-equivalence at every finite prime, contains
exactly
\begin{equation}\label{eq:app-general-genus}
 2^{|\mathcal P|-1}|\Pic(O)|^2
\end{equation}
integral classes. No prior restriction to a rational
orbit is needed. The sites are labelled; the integral changes
of basis may have either determinant sign.
\end{lemma}
\begin{proof}
First let \(T\) be any integer tensor locally equivalent
to the base tensor \(T_\ast=\mul(O,O,\fa_0^{-1})\). The covariance
\eqref{eq:cube-discriminant-covariance} shows that their
nonzero integer discriminants have the same valuation at
every prime, and that their ratio is a square in every
\(\Q_p\). The ratio is therefore \(1\) or \(-1\);
the latter is not a square in \(\Q_3\), so it is \(1\).
Their common rational discriminant square class defines \(M\).

Here is a direct rational-orbit argument. Choose an
invertible rational linear combination \(U\) of the two output
slices of \(T\); it exists because the determinant pencil is
nonzero and \(\Q\) is infinite. After rational input and output
changes the slices are \(1_2,C\). The characteristic
polynomial of \(C\) has the nonsquare discriminant class of
\(M\). Hence \(\Q[C]\simeq M\), and the second input space is
a rank-one module over this field. Identify \(C\) with
multiplication by \(c\in M\setminus\Q\). The trace pairing
identifies the first input functional with an element \(x\in M\);
the bilinear map becomes
\begin{equation}\label{eq:app-pencil-multiplication}
 (x,y)\longmapsto
 \bigl(\Tr_{M/\Q}(xy),\Tr_{M/\Q}(cxy)\bigr).
\end{equation}
Since \(1,c\) form a basis and the trace pairing is
nondegenerate, the map
\(z\mapsto(\Tr(z),\Tr(cz))\) is an isomorphism.
Thus \(T\) is rationally equivalent to multiplication in
\(M\), without any projective-cube hypothesis. Its integer
lattices give a presentation \(\mul(I,J,K)\) with
\(IJ\subseteq K\).

Apply the proof of Lemma~\ref{lem:isotopy} over each
\(\Q_p\). A local isomorphism scales the two input lattices,
scales the output by their product, and applies one common
automorphism of \(M\otimes\Q_p\). That automorphism is
identity or conjugation and preserves \(O_p\).
Thus all three multiplier orders are \(O_p\) locally,
hence \(O\) globally. By Lemma~\ref{lem:quadratic-lattices},
the three lattices are invertible over \(O\).
Their relative ideal \(\fa=IJK^{-1}\) equals \(O_p\) outside
\(\mathcal P\) and equals either \((\fa_0)_p\) or its
conjugate at each \(p\in\mathcal P\).
These are exactly \(2^{|\mathcal P|}\) orientation patterns.

Every pattern defines an invertible ideal
\(\fa_\varepsilon\): choose the prescribed prime powers in
the maximal order and contract to \(O\), which is maximal
on their support. For this pattern all triples are exactly
\((I,J,\fa_\varepsilon^{-1}IJ)\), with
\(([I],[J])\in\Pic(O)^2\). Conversely every such triple is
locally jointly isomorphic to the base triple, using local
generators and the selected local conjugation.
The global isomorphism formula
\eqref{eq:triple-isomorphism} shows that in a fixed pattern
two triples are isomorphic exactly when their ordered
Picard pairs agree. Indeed scalar multipliers cancel from
the relative ideal, while conjugation changes the pattern.
Across patterns, the only further identification is one
simultaneous reversal by global conjugation. It has no fixed
pattern since \(\mathcal P\ne\varnothing\). This proves
\eqref{eq:app-general-genus} under ordinary labelled
\(\GL_2(\Z)^3\)-equivalence, with no additional orientation
or determinant-one quotient.
\end{proof}

\subsection{One exact class in genera of unbounded size}\label{subsec:prime-discriminant}

Let \(\ell\) be a prime with \(\ell\equiv7\pmod8\), and set
\(M=\Q(\sqrt{-\ell})\),
\(R=S=\Z[\theta]\), where \(\theta=(1+\sqrt{-\ell})/2\).
Choose \(\beta\in S\) such that \(q=\Nm(\beta)>1\),
\(\gcd(q,\ell)=1\), and the ideals \((\beta)\) and
\((\bar\beta)\) are coprime. Use the parameters
\begin{equation}\label{eq:app-prime-task}
 \alpha=\beta^6,\quad m=q^6,\quad H=\ell,\quad
 U=q,\quad D=\ell q,\quad W=q^3.
\end{equation}
These satisfy the standing hypotheses. Indeed, multiplying the
inverse evaluation matrix by \(\ell\) makes it integral, and coprimality
of the conjugate ideals gives concentration at every prime of \(q\),
including primes occurring to higher powers.

\begin{corollary}\label{cor:unique-prime}
For the task \eqref{eq:app-prime-task}, exactly one integral
class is an exact minimum-format catalyst attaining all three
determinantal bounds, across all multiplier orders. It is represented by
\begin{equation}\label{eq:app-prime-catalyst}
 \mul(S,S,\beta^{-3}S).
\end{equation}
Writing \(c_\ell=|\Cl(S)|\) and \(\omega(q)\) for the number
of distinct prime divisors of \(q\), the full unmarked integral genus
of this tensor has
\begin{equation}\label{eq:app-prime-genus}
 2^{\omega(q)-1}c_\ell^2
\end{equation}
classes. Every class in this genus is locally exact at every
prime. These genus sizes are unbounded as the permitted tasks vary.
\end{corollary}

\begin{proof}
Here \(r=1\) and \(|\Delta_M|=\ell\). The conductor bound
\eqref{eq:bound} implies \(g^6\mid\ell^3\), hence \(g=1\).
Thus every exact equality case has multiplier order \(S\).
In the orientation selected by \(\alpha\), we have
\(\fa=(\beta^3)S\) and \(\chi=\sqrt{-\ell}\). Consequently
\begin{equation}\label{eq:app-prime-B}
 \fB=
 \left(\frac{D}{q\chi}\right)^3S
 =(\sqrt{-\ell})^3S.
\end{equation}
The equality of ideals ignores the harmless sign of the
generator. The only prime ideal in the support of \(\fB\) is
\(\mathfrak p=(\sqrt{-\ell})S\), the unique ramified prime of \(M\).
It is principal. Unique factorization of ideals in \(S\) therefore
shows that every factor in every integral factorization of \(\fB\)
is principal. Theorem~\ref{thm:factorization} reduces exactness to
\([I]^2=[J]^2=1\).

We give a direct proof that \(\Cl(S)[2]\) is trivial.
If \([I]^2=1\), then \(\bar I=uI\) for some \(u\in M^\times\),
because conjugation inverts ideal classes. Taking norms gives
\(u\bar u=1\). If \(u\ne-1\), put \(v=1+u\); if \(u=-1\),
put \(v=\sqrt{-\ell}\). In both cases \(u=v/\bar v\), so
\(vI\) is invariant under conjugation. In its prime ideal factorization,
the exponents at conjugate split primes agree. Their products are
rational principal ideals; the inert prime ideals are also rational
principal ideals, and the sole ramified prime is principal.
Hence \(vI\), and therefore \(I\), is principal. This proves the
unique exact class assertion, and \eqref{eq:app-prime-catalyst}
is exact by Theorem~\ref{thm:factorization}.

Lemma~\ref{lem:app-genus-exhaustion} applies to the full
genus, without a rational-orbit restriction. At each \(p\mid q\) the relative ideal
may have exponent \(3v_p(q)\) at either of the two split primes.
These are the two locally conjugate orientations. At every other
prime its relative ideal is the unit ideal. For any fixed orientation
pattern, the triples are
\((I,J,\fa_\varepsilon^{-1}IJ)\), with
\(([I],[J])\in\Cl(S)^2\), and distinct pairs are distinct marked
classes by the scalar-isotopy argument. Conversely, a tensor in the
genus has locally these maximal-order rank-one lattices, so it has
this form. There are \(2^{\omega(q)}\) orientation patterns.
One global conjugation reverses every orientation simultaneously.
It fixes no pattern, since \(q>1\). Quotienting by this free
involution gives \eqref{eq:app-prime-genus}. All these classes are
locally jointly isomorphic to \eqref{eq:app-prime-catalyst};
\eqref{eq:app-local-transport} proves actual local exactness.
Only the globally selected orientation can be exact, by
Theorem~\ref{thm:classification}.

It remains to prove unboundedness without a class-number
asymptotic. The prime 2 splits in \(S\), since the polynomial of
\(\theta\) has two distinct roots modulo 2. Let a prime
\(\mathfrak p_2\) above 2 have order \(k\) in \(\Cl(S)\).
A generator \(z=a+b\theta\) of \(\mathfrak p_2^k\) is integral
and cannot be rational: a rational principal ideal has equal
exponents at the two primes above 2. Thus \(b\ne0\), and
\begin{equation}\label{eq:app-class-lower}
 2^k=\Nm(z)=\left(a+\frac b2\right)^2+\frac{\ell b^2}{4}
 \ge\frac{\ell}{4},
 \qquad c_\ell\ge k\ge\log_2(\ell/4).
\end{equation}
There are infinitely many primes \(\ell\equiv7\pmod8\).
For completeness, if their proposed finite product is \(P\), every
prime divisor \(s\) of \(8P^2-1\) has 2 as a quadratic residue,
since \((4P)^2\equiv2\pmod s\). The supplementary law for 2 gives
\(s\equiv1\) or \(7\pmod8\). Their product, counting multiplicities, is \(7\pmod8\), so
at least one divisor is \(7\pmod8\), and none divides \(P\).
This contradicts finiteness. For every such \(\ell\) take
\(\beta=\theta\). Its norm is \((\ell+1)/4>1\), coprime to
\(\ell\), and \(\theta+\bar\theta=1\) makes the conjugate ideals
coprime. Equation~\eqref{eq:app-class-lower} now proves the claimed
unbounded genus sizes.
\end{proof}

\begin{example}\label{ex:disc23}
For \(\ell=23\), put
\(\mathfrak p_2=(2,\theta)\) and \(\mathfrak p_3=(3,\theta)\).
The norm form and direct ideal multiplication give
\begin{equation}\label{eq:app-disc23-identities}
 (\theta)=\mathfrak p_2\mathfrak p_3,\qquad
 (1+\theta)=\bar{\mathfrak p}_2^{\,3},\qquad
 \Nm(a+b\theta)=a^2+ab+6b^2.
\end{equation}
Minkowski's bound \(2\sqrt{23}/\pi<4\) shows that these prime
ideals and their conjugates generate the class group. The displayed
relations make it cyclic of order dividing 3. There is no element
of norm 2: for \(b\ne0\) the norm is at least \(23/4\), and for
\(b=0\) it is a square. Thus \(\mathfrak p_2\) is not principal,
and \(\Cl(S)\simeq C_3\). Two tasks are listed in
Table~\ref{tab:disc23}. The coprimality conditions hold in both:
for the second, the norm 59 is prime and the sum of the conjugate
elements is 12.
\begin{table}[ht]
\centering
\caption{Class counts from Corollary~\ref{cor:unique-prime} for \(\ell=23\).}\label{tab:disc23}
\begin{tabular}{ccccc}
\toprule
\(\beta\)&\(q\)&\(D\)&
Full genus&Exact classes\\
\midrule
\(\theta\)&6&138&18&1\\
\(5+2\theta\)&59&1357&9&1\\
\bottomrule
\end{tabular}
\end{table}
\end{example}

\subsection{Four exact classes in a Gaussian genus of size 324}\label{subsec:gaussian}

There is also an unbounded separation in the fixed field
\(M=\Q(i)\). Let \(t\ge1\), \(e=3t\), and \(f=3^e\). Put
\begin{equation}\label{eq:app-gaussian-task}
 \begin{gathered}
 R=O=O_f,\qquad \beta=1+2fi,\qquad q=1+4f^2,\qquad
 \alpha=\beta^6,\qquad m=q^6,\\
 H=2f,\qquad U=q,\qquad D=2f\,3^tq,\qquad W=q^3 .
 \end{gathered}
\end{equation}
The ideals of \(\beta,\bar\beta\) are coprime: a common
prime divides their sum 2, whereas \(q\) is odd. Also
\(\gcd(q,2f)=1\), so the standing hypotheses hold. Here
\(T_0=O\), \(\chi=2fi\), and
\begin{equation}\label{eq:app-gaussian-B}
 \fa=(\beta^3)O,\qquad
 \fB=\left(\frac{D}{q\chi}\right)^3O=(if)O .
\end{equation}

\begin{corollary}\label{cor:gaussian-four}
In the marked family
\(\mul(I,J,\beta^{-3}IJ)\), with
\(([I],[J])\in\Pic(O_f)^2\), exactly four classes are exact.
They are the pairs in \(\Pic(O_f)[2]^2\), and
\begin{equation}\label{eq:app-gaussian-pic}
 |\Pic(O_f)|=2\cdot3^{e-1},\qquad |\Pic(O_f)[2]|=2.
\end{equation}
All classes in this family are locally exact at every
prime. They have the same rational tensor class, multiplier
orders, relative ideal, maximal-order ideal classes, and full
marked local profile. For \(e=3\), this is a full unmarked
genus, containing 324 classes, of which exactly four are exact.
\end{corollary}

\begin{proof}
The additive quotient \(O/(if)O\) is cyclic of order
\(f^2\), generated by \(1\), since \((if)O=f^2\Z+fi\Z\).
For each \(d\mid f^2\) its corresponding intermediate lattice
\(C_d=d\Z+fi\Z\) is stable under \(fi\). These exhaust the interval
in \eqref{eq:finite-factor-interval}. Testing a multiplier against
\(d\) and \(fi\), and then multiplying the two bases, gives
\begin{equation}\label{eq:gaussian-colon}
 (O:C_d)=\Z+\frac{f}{d}i\Z,\qquad
 C_d(O:C_d)=\gcd(d,f^2/d)\Z+fi\Z .
\end{equation}
Since \(f\) is a power of \(3\), only \(d=1,f^2\) give
invertible ideals. The index of \((if)O\) is \(f^2>1\), so exactly
one factor is that ideal. The ordered factorizations are
\begin{equation}\label{eq:app-gaussian-factors}
 ((if)O,O,O),\qquad (O,(if)O,O),\qquad (O,O,(if)O).
\end{equation}
All three factor classes are trivial. By
Theorem~\ref{thm:factorization}, exactness is therefore precisely
\([I]^2=[J]^2=1\).

We recall the conductor quotient here with its ideal
interpretation. The Gaussian maximal order \(S=\Z[i]\) is
principal, since its norm is Euclidean. Scale any invertible
\(O\)-ideal \(I\) so that \(SI=S\). The conductor gives
\(fS\subseteq I\subseteq S\); local principality at 3 identifies
its residue modulo \(fS\) with a line generated by a unit.
Thus \(I=L_u=\Z u+fS\) for \(u\in(S/fS)^\times\).
Conversely any such residue unit gives a lattice with
\((L_u)_3=u(O_f\otimes\Z_3)\) and \((L_u)_p=S_p\) for
\(p\ne3\). Indeed \(uS+fS=S\), so multiplication gives
\(L_uL_v=\Z uv+fS=L_{uv}\). Taking \(v\) inverse to \(u\)
modulo \(fS\) proves invertibility. Two normalized ideals are in
the same ideal class exactly
when one is a Gaussian-unit multiple of the other, and
changing the residue-line generator multiplies \(u\) by a
rational unit. Consequently
\begin{equation}\label{eq:app-gaussian-quotient}
 \Pic(O_f)\simeq
 \frac{(S/fS)^\times}{(\Z/f\Z)^\times\langle i\rangle}.
\end{equation}
The numerator has \(8\cdot3^{2e-2}\) elements.
The rational unit group has \(2\cdot3^{e-1}\) elements, and
the class of \(i\) has order two modulo that group.
This proves the order in \eqref{eq:app-gaussian-pic}.
Its 2-primary subgroup has order two, so it has exactly two
elements killed by squaring. This proves the count four.

For local exactness, use the exact base triple
\((O,O,\beta^{-3}O)\). After normalizing \(SI=SJ=S\),
write \(I_3=u(O_f\otimes\Z_3)\) and \(J_3=v(O_f\otimes\Z_3)\).
Multiplication by \(u,v,uv\) gives a joint local isomorphism
from the base triple. At \(p\ne3\), the normalized ideals
are all maximal and multiplication by 1 suffices.
Formula~\eqref{eq:app-local-transport} gives an exact conversion
at every prime. The relative ideal is always \((\beta^3)O\);
the three multiplier orders are \(O\), and the three normalized
maximal-order ideal classes are trivial.

For \(e=3\), \(f=27\) and \(q=2917\). Trial division by
the primes at most 53 proves that \(q\) is prime.
Thus there is one relative-ideal orientation modulo global
conjugation. By Lemma~\ref{lem:app-genus-exhaustion},
every tensor in the genus has the same multiplier
order and the same invertible local lattice type; after this
orientation is fixed it belongs to the displayed
\(\Pic(O_{27})^2\)-family. No two pairs in this marking are
identified by conjugation, since the conjugate relative ideals
have disjoint nonempty support. The full genus consequently has
\(18^2=324\) classes, with \(2^2=4\) exact classes.
\end{proof}

The four classes have particularly simple representatives.
For every odd \(f\), put \(L=\Z(1+i)+fi\Z\). Then
\begin{equation}\label{eq:app-gaussian-L}
 L=i\bar L,\qquad L^2=iO_f.
\end{equation}
Indeed, \(L^2\) is generated by \(2i,-f+fi,-f^2\).
It contains \(f^2i\), and \(\gcd(2,f^2)=1\) gives \(i\);
it then contains \(f\). These generate \(iO_f\), and the
reverse inclusion follows from the displayed generators.
For the present \(f=3^e\), the class of \(L\) is nontrivial already modulo 3: its line
is neither the scalar nor the purely imaginary line, the
two possibilities supplied by Gaussian units.
Thus representatives of the exact pairs are
\begin{equation}\label{eq:app-four-pairs}
 (I,J)=(O_f,O_f),\ (L,O_f),\ (O_f,L),\ (L,L),
 \qquad K=\beta^{-3}IJ .
\end{equation}
For these pairs let \(a,b\in\{0,1\}\) record whether
\(I,J\) equal \(L\). The heavy-component scalars in the
sufficiency proof can be taken as
\begin{equation}\label{eq:app-four-scalars}
 \lambda=\chi i^a,\qquad \mu=\chi i^b,\qquad
 c=\frac{D^3\alpha}{m\lambda\mu}.
\end{equation}
Equation~\eqref{eq:app-gaussian-L} makes the first two
factor ideals equal to \(O_f\); the third is \((if)O_f\).
The construction of Theorem~\ref{thm:factorization} therefore
gives genuine integer matrices for all four based tensors.
The accompanying arithmetic witnesses normalize the identity
class by \(iO_f\) rather than \(O_f\); multiplication by \(i\)
identifies these two representatives, without changing the
class or the exactness assertion.

For reference, the fixed numerical task is
\begin{equation}\label{eq:app-324-parameters}
 \begin{gathered}
 f=27,\quad \beta=1+54i,\quad q=2917,\quad D=472554,\\
 W=24820429213,\qquad
 \alpha=-24667409195+2751841188i .
 \end{gathered}
\end{equation}
Each of the 320 excluded classes has a nontrivial square
in at least one input ideal class. The fraction of exact
classes in the displayed family is \(3^{-2(e-1)}\), which
tends to zero while the field remains \(\Q(i)\).
The count four concerns the specified common order and genus.
It does not assert that the task has only four exact classes
among all other multiplier orders.

\subsection{A nonnested-order stress test}
\label{subsec:nonnested}

Let \(M=\Q(i)\), \(R=O_6\), and \(O=O_9\).
Neither order contains the other. The relevant parameters are
\begin{equation}\label{eq:app-nonnested-orders}
 T_0=O_3,\quad h=18,\quad k=3,\quad
 \theta=6i,\quad\chi=36i.
\end{equation}
Put \(\beta=1+6i\), \(q=37\), \(\alpha=\beta^6\),
\(m=q^6\), and \(H=12\). Consider
\begin{equation}\label{eq:app-nonnested-triple}
 I=\Z(1+i)+9i\Z,\qquad J=O_9,\qquad K=\beta^{-3}I.
\end{equation}
Here \(\beta^3=-107-198i\in O_9\), and the relative
ideal is \(\fa=(\beta^3)O_9\). Both denominators in
Table~\ref{tab:nonnested} satisfy the task hypotheses and
give \(W=37^3\). Directly from \eqref{eq:parameters},
\begin{equation}\label{eq:app-nonnested-B}
 \fB=\left(\frac{D}{37\cdot36i}\right)^3O_3
 =\begin{cases}
 iO_3,&D=1332,\\
 27iO_3,&D=3996.
 \end{cases}
\end{equation}
\begin{table}[ht]
\centering
\caption{Norm and integrality from \eqref{eq:app-nonnested-B} and the constructed maps.}\label{tab:nonnested}
\begin{tabular}{ccccc}
\toprule
\(D\)&\(\Nm(\fB)\)&\(\fB\)&
Denominators of \(P,Q,V\)&
Conclusion\\
\midrule
1332&1&\(iO_3\)&\((1,1,3)\)&Impossible\\
3996&729&\(27iO_3\)&\((1,1,1)\)&Exact\\
\bottomrule
\end{tabular}
\end{table}

In the first row the norm bound holds with equality,
but \(i\notin O_3\), so \(iO_3\not\subseteq O_3\).
Equivalently, the bases of the two conversion ideals, in
the basis \((1,3i)\) of \(O_3\), are
\begin{equation}\label{eq:app-nonnested-bases}
 \begin{pmatrix}0&-3\\1/3&0\end{pmatrix},
 \qquad
 \begin{pmatrix}0&-81\\9&0\end{pmatrix}.
\end{equation}
The first matrix has absolute determinant one but is
not integral. Theorem~\ref{thm:factorization} excludes every
conversion for this candidate, and indeed every equality
candidate with common order \(O_9\) at that denominator.

For the second row, \(I'=O_3I\) satisfies
\(I'=i\bar I'\), while \(J'=O_3\).
The factorization
\((\fB_1,\fB_2,\fB_3)=(O_3,O_3,27iO_3)\) has the required
classes. Take \(\lambda=\chi i\), \(\mu=\chi\), and
\(c=D^3\alpha/(m\lambda\mu)\). The sufficiency construction
then produces the integer matrices. For both rows the
same formulas give rational maps satisfying the full
tensor equality; the two input maps are integral by their axis conditions.
At \(D=1332\) one has \(3\fB\subseteq O_3\), so multiplying
\(V\) by 3 gives both output axis inclusions, by
\eqref{eq:ordinary-output-integrality} and
\eqref{eq:heavy-factor-ideals}. Integrality of \(V\) itself
would contradict necessity. Its least denominator is therefore 3. Nonintegrality of one attempted matrix alone
would not prove impossibility. Here the ideal containment
obstruction proves it for every rational matching.
This example also makes the factor \(k\) in \(\chi\)
essential: \(\theta-\bar\theta=12i\) is not the relevant
axis-intersection parameter \(36i\).

\subsection{Smith optimality without exactness}\label{subsec:smith-negative}

The restriction to actual exact catalysts in
Theorem~\ref{thm:classification} cannot be dropped.
Take \(R=\Z[i]\) and
\begin{equation}\label{eq:app-negative-task}
 \alpha=(2+i)^5=-38+41i,\quad m=3125,\quad
 H=2,\quad D=10,\quad U=5,\quad W=25.
\end{equation}
All standing task hypotheses hold. On
\(O_5=\Z+5i\Z\), let the auxiliary bilinear map be
\((x,y)\mapsto exy\), with \(e=5i\). Its two output slices
in the basis \((1,e)\) are
\begin{equation}\label{eq:app-negative-slices}
 \begin{pmatrix}0&-25\\-25&0\end{pmatrix},
 \qquad
 \begin{pmatrix}1&0\\0&-25\end{pmatrix}.
\end{equation}
Each flattening has entry gcd one and gcd of its
two-by-two minors equal to 25. Thus all three Smith lists
are \((1,25)\), and the tensor is rationally of
\(\Q(i)\)-multiplication type. Nevertheless it is not an
exact catalyst.

To see the obstruction directly, express it as
\(\mul(O_5,O_5,e^{-1}O_5)\). Its maximal-order relative
ideal is \(eS\), whose two valuations above 5 are \((1,1)\).
For a heavy source component, the necessary projected
inclusion in \eqref{eq:normalized-heavy-inclusion}, derived before
imposing the optimal indices, requires
\begin{equation}\label{eq:app-negative-inclusion}
 \frac{D^3\eta(\alpha)}m\,
 \frac{\gamma(eS)}{eS}\subseteq S,
 \qquad \gamma,\eta\in\{1,\overline{\phantom{x}}\}.
\end{equation}
But \(\gamma(eS)=eS\), while the two valuations of
\(D^3\eta(\alpha)/m\) are \((3,-2)\) in one orientation
and \((-2,3)\) in the other. The inclusion is impossible.
This projection test is necessary for arbitrary coordinate
mixing, so a different block matching cannot repair the
failure. The example separates the Smith data from the
exactness condition; the Gaussian genus above goes further,
showing that even genuine local exactness at every prime
does not remove the global ideal-class obstruction.

\section*{Acknowledgments}
The authors used ChatGPT Pro to assist with mathematical development,
independent AI-assisted proof checks, exact computations, literature review
and bilingual preparation.
\pdfbookmark[1]{References}{bibliography}
\begingroup
\small\raggedright

\endgroup

\end{document}